\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Disproof of Euler's Convergence-Rate Criterion},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Leonhard Euler, binomial series, Taylor remainder, Newton's method, Schroeder iteration, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Euler's convergence-rate criterion]{A Disproof of Euler's Convergence-Rate Criterion}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026\quad\textsc{doi}\enspace\href{https://doi.org/10.5281/zenodo.25698415}{10.5281/zenodo.25698415}}
\keywords{Leonhard Euler, binomial series, Taylor remainder, Newton's method, Schr\"oder iteration, Lean}
\IfFileExists{A_Disproof_of_Euler's_Convergence-Rate_Criterion.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{A_Disproof_of_Euler's_Convergence-Rate_Criterion.zip} >>} file {A_Disproof_of_Euler's_Convergence-Rate_Criterion.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (A_Disproof_of_Euler's_Convergence-Rate_Criterion.zip) /UF (A_Disproof_of_Euler's_Convergence-Rate_Criterion.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(A_Disproof_of_Euler's_Convergence-Rate_Criterion.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in the PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip17\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@16\p@}{}{}
\makeatother
\begin{document}
\begin{abstract}
In \S9 of a memoir published in 1790, Euler states that his series for the root of $z^n = a$ converges faster the less $v^n$ differs from $a$, where $v$ is the starting value. We disprove this as a general rule for comparing starting values. For $z^n = 1$ and $0 < x < 1$, we determine which of the starts $x$ and $1/x$ gives the smaller error at every degree $N$: $x$ for $N < 2/n$, neither for $N = 2/n$, and $1/x$ for $N > 2/n$, although $1/x$ always has the larger residual. The reversal occurs arbitrarily close to the root. Dividing the residual by $v^n$ gives the correct asymptotic criterion. If the series is restarted after each truncation and $x^n \ge 1/2$, the advantage of $1/x$ persists under every common sequence of positive degrees, apart from one exceptional case for square roots. We verify the theorems in Lean.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\section{Two starts for the same square root}
Euler's memoir on approximation was presented in 1776 and published in 1790 \cite[p.~1]{B}. We translate his remark on $z^n=a$ in \S9 \cite[p.~20]{E}, normalizing the spelling.
\begin{quote}
{\itshape Eo promptius autem ista series ad veritatem appropinquabit, quo minus potestas $v^n$ a numero $a$ discrepat.\par}
\smallskip
\noindent ``The less the power $v^n$ differs from the number $a$, the more rapidly this series will approach the true value.''
\end{quote}
Both the original and the collected edition read $v^n$ \cite[p.~429]{O}. Bell's translation \cite[p.~4]{B} prints $z^n$, which equals $a$ by definition.

Euler starts $\sqrt{10}$ at $3$ and restarts at $19/6$ \cite[\S8]{E}. Compare the two fixed starts $3$ and $10/3$. Write $T_N$ for the sum through degree $N$ and $E_N$ for its absolute error.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & $v=3$ & $v=10/3$\\
\midrule
Residual $|v^2-10|$ & $1$ & $10/9$\\
$T_1$ & $19/6$ & $19/6$\\
$T_2$ & $683/216$ & $253/80$\\
$\lim_{N\to\infty} E_{N+1}/E_N$ & $1/9$ & $1/10$\\
\bottomrule
\end{tabular}
\end{center}
The midpoint of the two values of $T_2$ is $13661/4320$. Since
$10\cdot4320^2-13661^2=1079>0$, the larger value $253/80$ is closer to $\sqrt{10}$. Both series converge absolutely to the same root.

The start $3$ is closer to the root and has the smaller residual. It gives the larger error at every degree $N\ge2$. The same reversal occurs arbitrarily near the root. This disproves Euler's assertion if read as a rule for comparing any two starts by $|v^n-a|$. For two starts on the same side the comparison holds. In \S11, after a cubic example, Euler warns that the method can hardly succeed unless $v$ is near the root \cite[p.~21]{E}. That practical advice remains sound.

With a restart after each linear correction, the square-root runs agree after one step. For $z^3=1$, however, $4/5$ and $5/4$ give
\[
  |(4/5)^3-1|<|(5/4)^3-1|,\qquad
  1<\frac{157}{150}<\frac{253}{240}.
\]
The start $5/4$ gives $157/150$ and retains its advantage at every subsequent Newton step.

The new results are the sign rule in Theorem~\ref{main} and the persistence statement in Theorem~\ref{mixed}.

\newpage
\section{An exact comparison at every degree}
For $a,b>0$ and $0<\alpha<1$ put
\[
 T_N(b)=b^\alpha\sum_{j=0}^N\binom{\alpha}{j}
       \left(\frac{a-b}{b}\right)^j,\qquad E_N(b)=|T_N(b)-a^\alpha|.
\]
Euler's series has $\alpha=1/n$ and centre $b=v^n$. Call $b$ and $c$ reciprocal about $a$ if $bc=a^2$.

\begin{theorem}\label{main}
If $0<b<a$ and $c=a^2/b$, then for every integer $N\ge0$,
\begin{equation}\label{sign}
 \operatorname{sgn}(E_N(b)-E_N(c))=\operatorname{sgn}(N-2\alpha).
\end{equation}
For any centre $b>0$ different from $a$, the ratio $E_{N+1}(b)/E_N(b)$ tends to $|1-a/b|$.
\end{theorem}
\begin{proof}
Set $C_N=(\alpha-N)(-1)^N\binom{\alpha}{N}>0$. All but the last term cancel in
\[
 \frac{d}{dt}\left[(1-t)^{-\alpha}\sum_{j=0}^N\binom{\alpha}{j}(-t)^j\right]
       = C_N t^N(1-t)^{-1-\alpha}.
\]
The expression in brackets is $1$ at zero and $T_N(b)/a^\alpha$ at $t=1-a/b$. Thus, for any $b<a<c$, writing $p=a/b-1$ and $q=1-a/c$ gives
\begin{equation}\label{mom}
 \frac{E_N(b)}{a^\alpha C_N}=\int_0^p\frac{t^N\,dt}{(1+t)^{1+\alpha}},
 \qquad
 \frac{E_N(c)}{a^\alpha C_N}=\int_0^q\frac{t^N\,dt}{(1-t)^{1+\alpha}}.
\end{equation}
The signs of $T_N-a^\alpha$ on the lower and upper sides are $(-1)^{N+1}$ and $+1$, respectively. Each error increases with distance from $a$ on its side. For reciprocal centres $p=q/(1-q)$. The derivative in $q$ of the first integral minus the second is
\[
 q^N\big[(1-q)^{\alpha-1-N}-(1-q)^{-1-\alpha}\big].
\]
Its sign is that of $N-2\alpha$ since $0<1-q<1$. Both integrals vanish at zero.

For either integral $J_N$ in \eqref{mom}, with endpoint $u$, $J_{N+1}/J_N$ is a weighted mean of $t$. For $0<s<r<u$ the mass on $[0,s]$ divided by that on $[r,u]$ is $O((s/r)^N)$, by positivity and continuity of the weight multiplying $t^N$. The mean therefore tends to $u$. Finally $C_{N+1}/C_N=1-\alpha/(N+1)\to1$.
\end{proof}

If $a/2<b<a$, then $c-a=(a/b)(a-b)>a-b$, yet
\[
 (c-a)/c=(a-b)/a<(a-b)/b<1.
\]
Both binomial series converge absolutely. Taking $b\uparrow a$ brings both starts arbitrarily close to the root. For $n\ge2$ the lower start wins at degree zero. Degree one is a tie for $n=2$, and the upper start wins at every other positive degree.

\begin{corollary}[The corrected rule]\label{rule}
Put $\rho(b)=|a-b|/b$. For any positive centres $b,c$, if $\rho(b)<\rho(c)$ then $E_N(b)<E_N(c)$ for all sufficiently large $N$. If $b<a<c$ and $\rho(b)=\rho(c)$, then $E_N(b)<E_N(c)$ for every $N\ge0$.
\end{corollary}
\begin{proof}
The case $b=a$ is immediate. Otherwise, if $\rho(b)<\rho(c)$, Theorem~\ref{main} gives
\[
 Q_N=\frac{E_N(b)}{E_N(c)},\qquad
 \frac{Q_{N+1}}{Q_N}\longrightarrow\frac{\rho(b)}{\rho(c)}<1,
\]
so $Q_N\to0$. If $b<a<c$ and $\rho(b)=\rho(c)$, the integrals in \eqref{mom} have the same endpoint, and $(1+t)^{-1-\alpha}<(1-t)^{-1-\alpha}$ for every $t>0$ in the interval.
\end{proof}
For Euler's series this means dividing $|v^n-a|$ by $v^n$. This gives $1/9$ and $1/10$ in the opening example.

\newpage
\section{Newton steps}
For the equation $z^n=1$, write $S_m(x)=T_m(x^n)$ with $a=1$, $\alpha=1/n$. Then $H(x)=S_1(x)=x+(1-x^n)/(nx^{n-1})$ is Newton's map.
\begin{theorem}\label{newton}
If $0<x<1$ and $n>2$ is an integer, then $|1-x^n|<|1-x^{-n}|$, yet $1<H^k(1/x)<H^k(x)$ for every $k\ge1$, where $H^k$ denotes iteration.
\end{theorem}
\begin{proof}
The residual inequality follows from $x^{-n}-1=(1-x^n)/x^n$. Both first images exceed $1$ by the signed remainder above. Equation \eqref{sign} ranks them at degree one. On $(1,\infty)$, $H$ is strictly increasing by \eqref{mom}, so induction gives the claim.
\end{proof}

\subhead{Size of the effect}
For cube roots the first-step advantage is small near $1$. For $0<x<1$, factoring the two errors gives
\[
 \frac{H(x)-1}{H(1/x)-1}-1
 =\frac{2x+1}{x(x+2)}-1=\frac{1-x^2}{x(x+2)}.
\]
Thus the first error from $x$ exceeds that from $1/x$ by about $0.67\%$ at $x=0.99$ and $0.067\%$ at $x=0.999$.

\section{Changing the degree at each step}
Let $n\ge2$ be an integer and choose any positive integers $m_0,m_1,\ldots$. From each start $u_0>0$ form $u_{k+1}=S_{m_k}(u_k)$.

\begin{theorem}\label{mixed}
All iterates remain positive for every choice of degrees if and only if $u_0^n\ge1/2$. On this domain
\begin{equation}\label{rate}
 |u_k-1|\le(1-1/n)^k |u_0-1|,
\end{equation}
and the factor $1-1/n$ is best possible. Start two runs at $x_0=x$ and $y_0=1/x$ with $0<x<1$, $x^n\ge1/2$, using the same degrees. For all $k\ge1$,
\[
 y_k>1,\qquad |y_k-1|<|x_k-1|,
\]
except when $n=2$ and $m_0=1$, in which case $x_k=y_k$ for all $k\ge1$.
\end{theorem}
\begin{proof}
Suppose $u>0$, $u^n\ge1/2$ and $u\ne1$. The endpoint in \eqref{mom} is at most one, so $t^m\le1$ throughout the interval. Thus $J_m\le J_0$ and $C_m\le C_1=(1-\alpha)C_0$ for $m\ge1$. Since $S_0(u)=u$, we obtain
\[
 |S_m(u)-1|=C_mJ_m\le (1-1/n)C_0J_0=(1-1/n)|u-1|.
\]
A start below $1$ therefore moves strictly upward. A start above $1$ stays above it by the signed remainder. The root is fixed, so the domain is invariant. Induction gives \eqref{rate} and convergence to $1$. The factor is sharp since $H(u)=(1-1/n)u+u^{1-n}/n$, so any smaller factor fails for sufficiently large $u$.

Below the threshold the limiting error ratio exceeds one. The even truncations lie below $1$ and their errors grow without bound, so all sufficiently large even first degrees give negative iterates.

For $n=2$ one has $H(x)=H(1/x)$, giving the stated exception. Otherwise the first comparison follows from \eqref{sign}. Suppose $y>1$ and $|y-1|<|x-1|$ at a later step. If $x>1$, use strict increase of $S_m$ above $1$. If $x<1$, then $y<2-x<1/x$, so
\[
 0<S_m(y)-1<S_m(1/x)-1\le |S_m(x)-1|.
\]
Here the last inequality is \eqref{sign}. This proves persistence for any common next degree.
\end{proof}

\newpage
\section{Relation to earlier work}
\subhead{Choosing a Newton start}
King and Phillips \cite{KP} showed how to choose a square-root approximation over an interval by minimizing the maximum absolute logarithmic error. For a root normalized to $1$, the logarithmic errors of $x$ and $1/x$ are opposite, and one Newton step gives the same value from either start. Phillips \cite[Thm.~1 and Cor.~2]{P} constructed a generalized logarithmic error for higher roots. Meinardus and Taylor \cite[p.~1221]{MT} review why the optimal starting approximation is independent of the number of Newton steps.

One can also deduce Theorem~\ref{newton} from Phillips's analysis. In our notation his formula \cite[Eq.~(4), p.~386]{P} pairs the positive starts $u(-s)$ and $u(s)$ given by
\[
 u(s)^n=\frac{1}{n-1}\sum_{j=1}^{n-1}e^{2js}.
\]
These starts have opposite generalized errors and the same first Newton iterate \cite[pp.~385--386]{P}. For $s>0$ and $n>2$, Cauchy--Schwarz gives $u(-s)u(s)>1$, with strictness because the terms $e^{js}$ are unequal. Thus if $x=u(-s)$, then $1<1/x<u(s)$ and
\[
 H(1/x)<H(u(s))=H(x).
\]
As $s$ increases from zero to infinity, $u(-s)$ decreases from $1$ to $0$. The monotonicity used for subsequent steps already appears in Phillips's proof \cite[pp.~384--385]{P}. We therefore make no priority claim for Theorem~\ref{newton}.

\subhead{Series and restarts}
Hua \cite[\S12]{H} discusses Euler's restart at $19/6$. The maps $S_m$ are classical Schr\"oder iterations \cite{CL}. Cardoso and Loureiro \cite[Prop.~3.2]{CL2} prove fixed-degree convergence for $u_0^n>1/2$. Guo and Lu \cite[Eq.~(6), Thm.~8]{GL} use the normalized residual and give a matrix error bound. We found no earlier statement of the sign rule \eqref{sign} for every degree or of the persistence of the reciprocal comparison under arbitrary common changes of degree.

\smallskip\noindent{\footnotesize\textbf{Formal verification.} \leanarchive\ Lean 4.37.1 verifies Theorems~\ref{main}--\ref{mixed}, Corollary~\ref{rule} and the numerical examples.\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}